\documentclass[11pt,a4paper]{article}
\usepackage{standalone}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,backgrounds}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.5in,vmargin=28.5mm,hcentering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{booktabs,needspace}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{26,64,108}
\usepackage[colorlinks,linkcolor=linkblue,citecolor=black,urlcolor=linkblue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{appendixcorollary}{Corollary}[section]
\newtheorem*{maintheorem}{\hyperref[thm:main]{Theorem~\ref*{thm:main}}}
\newcounter{proofstep}[subsection]
\newcommand{\proofstep}[1]{%
  \par\Needspace{4\baselineskip}\smallskip\noindent\refstepcounter{proofstep}%
  \textbf{Step~\theproofstep.} \textit{#1.}\enspace\ignorespaces}
\newcommand{\technique}[1]{\textbf{#1}}
\numberwithin{equation}{section}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\ind}{\mathbf{1}}
\hypersetup{pdfkeywords={Multi-unit auctions, truthfulness, value queries, social welfare},pdfauthor={Tingyi Lin, Yichen Shi, Hongrui Xie},pdftitle={The Query Complexity of Truthful Multi-Unit Auctions}}

\begin{document}

\title{\vspace*{72pt}The Query Complexity of Truthful Multi-Unit Auctions}
\author{%
  \Large Tingyi Lin\thanks{Tropic Research Institute and UIUC.
    \texttt{tingyi3 [at] illinois [dot] edu}}
  \and
  \Large Yichen Shi\thanks{Zhongnan University of Economics and Law.
    \texttt{shiyichen [at] stu [dot] zuel [dot] edu [dot] cn}}
  \and
  \Large Hongrui Xie\thanks{Marshall School of Business, University of Southern California.
    \texttt{hongruix [at] usc [dot] edu}}}
\date{}
\maketitle

\vspace{26pt}
\begin{abstract}
Two bidders compete for \(m\) identical units. A value query asks
one bidder what a given quantity is worth. Welfare is the sum of
the bidders' values for the quantities they receive. Selling all
units to the higher bidder at the lower bid guarantees half the
optimal welfare with two queries. What does it take to guarantee
more? Suppose the auction is deterministic and each bidder does
best by telling the truth whatever the other reports. For every
\(m\), we show that any guarantee above one half requires all
\(2m\) value queries in the worst case, even to compute the
allocation alone. The improvement may shrink with \(m\).

Values are arbitrary nondecreasing functions of quantity. The
auction may leave units unsold. Dobzinski and Nisan~\cite{dn07,dn10}
achieve one half with a query count polynomial in the number of
bidders and the logarithm of the supply. They proved optimality
under this budget for auctions invariant under a common rescaling
of values~\cite{dn11,dn15}. We remove this restriction.
For \(m\ge2\), we identify a short interval for the values of
positive quantities. \emph{Weighted welfare} is the first bidder's
value plus a fixed positive multiple of the second's. One weight
works for all reports in this interval. Assigning all unsold units
to either bidder must maximize weighted welfare. Computing the
allocation requires \(\Omega(m)\) bits of communication even
with arbitrary messages.
\end{abstract}

\section{Introduction}\label{sec:introduction}

Alice and Bob bid for a million identical units. Ask each bidder
what the full supply is worth. Give it to the higher bidder
at the lower bid. In this \technique{second-price auction} each bidder does
best by telling the truth. The sum of their values for the full
supply bounds the welfare of any split. The winner's value is at
least half that sum. How many values must a deterministic truthful
auction ask for to guarantee \(50.0001\%\) of the optimum?

Each bidder has a table of nonnegative values for quantities
from one to \(m\), the number of units. Values are nondecreasing
and zero units are worth zero. Welfare is the sum of the values
of the quantities assigned. The auction may leave units unsold.
Each bidder maximizes her value less her payment. An auction is
truthful if reporting the true table is a dominant strategy
whatever the others report. Each value query reads one table
entry and may depend on earlier answers.

For any number of bidders, Dobzinski and Nisan~\cite[Theorem~3.8]{dn10}
give a deterministic truthful auction with a \technique{one-half
guarantee}. Its query count is polynomial in the number of bidders
and the logarithm of the supply. Can such an auction beat one half
within this budget? Dobzinski and Nisan posed this question
in 2007~\cite{dn07,dn10}. With two bidders, a deterministic
truthful auction that must sell all units needs at least \(m\)
value queries for any fixed guarantee above one half.
Nisan~\cite[Theorem~11 and the following paragraph]{nisan15}
credits this bound to Lavi, Mu'alem and Nisan~\cite{lmn03} and
asks, \textquotedblleft Can we extend this theorem to hold without
the requirement of always allocating all items?\textquotedblright{}
Nisan~\cite[Research Goal]{nisan26} calls the broader question
of beating one half within the polynomial query budget
\textquotedblleft probably the simplest concrete open
problem that directly studies the clash between computational
complexity and incentive compatibility\textquotedblright.

\subsection{Our Results}\label{sec:results}

\begingroup
\setlength{\fboxrule}{.55pt}
\setlength{\fboxsep}{8pt}
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\begin{maintheorem}[Main Theorem, informal]
Fix any positive number of units and any welfare target above
one half of the optimum. Suppose a deterministic truthful auction
for two bidders meets this target on every input. Every deterministic
algorithm that computes its allocation by value queries must read
both bidders' entire tables on some input.
\end{maintheorem}
\end{minipage}}\par
\endgroup\vspace{4pt}

\smallskip
\noindent
For a million units, raising the guarantee from \(50\%\) to
\(50.0001\%\) raises the cost from two queries to two million.
Even a gain tending to zero with supply costs as much
(Theorem~\ref{thm:main}, Section~\ref{sec:bound}).

For \(m\ge3\), computing the allocation requires \(\Omega(m)\) bits
in the worst case even with arbitrary messages. The protocol
may err with probability at most one third on each input
(Corollary~\ref{cor:communication}, Section~\ref{sec:communication}).

A restriction on how the auction divides the supply drives both
lower bounds. Weighted welfare is Alice's value plus a fixed
positive multiple of Bob's. For \(m\ge2\), when all positive
quantities have values in a short interval,
assigning all unsold units to either bidder must maximize weighted
welfare (Theorem~\ref{thm:local}).

For \(m\ge3\), the same weight works whenever both bidders value
one unit at zero, however far apart their other values are.
It also determines each payment up to a term depending only on
the other bidder's report. Theorem~\ref{thm:zero} in
Section~\ref{sec:zero} obtains these conclusions without the
invariance to rescaling assumed by Dobzinski and
Nisan~\cite[Theorem~5.2]{dn15}.

\subsection{Why the Result Matters}\label{sec:meaning}

Without truthfulness, at most \(2{,}081\) value queries suffice for
\(99\%\) of optimal welfare in the million-unit example.\footnote{We
adapt Nisan's \technique{rounding algorithm}~\cite[Theorem~6]{nisan15}.
Ask both bidders for their full-supply values. For each whole
percentage from \(1\%\) to \(99\%\) of the larger value, find the
smallest quantity Alice values at least that much, if any, by
\technique{binary search} (at most twenty queries). Ask Bob what
the rest is worth. Take the best split found, including giving
Bob everything. Rounding Alice's value in an optimal split down to
a tested level or zero costs at most one percent of the larger value.
Bob gets at least as many units, and the optimum is at least the
larger value.}
Without determinism, a random choice among truthful auctions
gets arbitrarily close to the optimum in expectation with
polynomially many queries for any fixed accuracy~\cite[p.~4]{voecking19}.
Without the query budget, a truthful auction can find the optimum
by reading all \(2m\) values~\cite[Proposition~2.3]{dn11}.
With all three restrictions, one half is best. A guarantee for
any number of bidders must hold for two, and \(2m\) eventually
exceeds any polynomial in \(\log m\).

\Needspace{9\baselineskip}
\subsection{What Truthfulness Forces}\label{sec:prices}

Why should a small improvement require exact information?
In a truthful auction, Bob's report fixes the price Alice pays
for each quantity she can obtain. We compare the price of all
units with the lowest price for at least a specified quantity.
We test these price differences across reports on the same two
bids for the full supply. A disagreement would force two winners.

Let \(\alpha\in(1/2,1]\) be the promised fraction of the optimum.
Suppose \(m\ge2\) and both bidders value every positive quantity
in \([1,2\alpha)\). Serving both yields at least two. Serving
only one falls short of the guarantee.

Write \(A(i),B(i)\) for Alice's and Bob's values for \(i\) units.
There is a single weight \(w>0\) for all these reports.
For \(1\le i<m\), Alice's price for all units exceeds her lowest
price for at least \(i\) units by \(wB(m-i)\). Giving all unsold
units to either bidder therefore yields a split maximizing
weighted welfare (Theorem~\ref{thm:local}, Section~\ref{sec:reading}),
\[
    A(i)+wB(m-i)\qquad\text{over }0\le i\le m.
\]
If the maximizing split is unique, the auction must implement it.

\subsection{Why the Result Is Unexpected}\label{sec:unexpected}

With four units, equal weights and a \(55\%\) target, a one-cent
change can force a different allocation even when every allocation
serving both bidders clears the target. Suppose each bidder values
one through four units at \(\$1.02\), \(\$1.04\), \(\$1.06\),
and \(\$1.08\). Giving each just one unit and leaving two
unsold yields \(\$2.04\) out of a possible \(\$2.08\).

\begin{table}[htbp]
\centering
\caption{Welfare in cents when Bob gets the remaining units. Only
Alice's value for two units changes. Bold entries mark the best
splits in each column.}\label{tab:cent}
\medskip
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}ccccc@{}}
\toprule
& & \multicolumn{3}{c}{Alice's value for two units in cents} \\
\cmidrule(lr){3-5}
Alice's units & Bob's units & 103 & 104 & 105 \\
\midrule
1 & 3 & \textbf{208} & \textbf{208} & 208 \\
2 & 2 & 207 & \textbf{208} & \textbf{209} \\
3 & 1 & \textbf{208} & \textbf{208} & 208 \\
\bottomrule
\end{tabular*}
\end{table}

The algorithm must nevertheless read Alice's value for two units.
At \(104\) cents all three splits in Table~\ref{tab:cent} yield
\(208\) cents. If Alice gets two units, lowering her value
for two by a cent rules out that choice. If she gets any other
quantity, raising the value by a cent makes two her only possible
quantity. An algorithm that skips this entry in the middle column
sees exactly the same answers after the change.

For any supply of at least three units we can make all the
quantities from one to \(m-1\) tie. We choose a small constant
increase in Bob's value per additional unit and make Alice's
increase \(w\) times as large. The same argument now applies
to every entry below \(m\) in either table on this one input.
With two units the only split that gives both bidders something
gives each one unit. We compare that split with giving one bidder
both units.

\subsection{Idea of the Proof}\label{sec:idea}

Truthfulness compares Alice's reports while Bob's report stays
fixed. How can we compare her prices across Bob's reports?
Consider reports with a \emph{quantity threshold}, the smallest
number of units worth anything to the bidder. Her value stays
constant from that threshold through \(m-1\). She may have extra
value for the full supply.

Suppose the two thresholds fit within the supply and the values
at the thresholds are close enough. If neither bidder gets all
units, missing either threshold would violate the welfare
guarantee. Both thresholds must then be met.

Keep the thresholds and the values at them fixed. When Bob's
extra value is zero, there is a \emph{cutoff} \(X\) for
Alice's total bid. She wins all units above \(X\) and gets
fewer below it. Reverse the roles to define Bob's cutoff \(Y\).

The key is to turn these cutoffs into predictions about the
same bids, whatever the original reports. Let Alice and
Bob bid \(S,T>0\) for the full supply and zero for all smaller
quantities. Lemma~\ref{lem:order} changes one report at a time
to show that Alice must win if \(S>X\) and \(T<Y\). Bob must win
if \(S<X\) and \(T>Y\). If another pair satisfied \(X'<X\) and
\(Y'>Y\), every bid pair in the dark rectangle of
Figure~\ref{fig:cutoffs}(a) would force two winners.

\begin{figure}[!hb]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  axis/.style={draw=otblue, line width=.65pt, -{Stealth[length=5pt]}},
  cutoff/.style={draw=otblue, line width=.65pt, dash pattern=on 3pt off 2pt},
  tick/.style={draw=otblue, line width=.55pt},
  lbl/.style={text=otblue, inner sep=2pt},
  winner/.style={lbl, align=center, font=\footnotesize},
  corner/.style={circle, draw=otblue, fill=otblue!0, line width=.7pt,
                 inner sep=0pt, minimum size=4.5pt}
]
  \definecolor{otblue}{gray}{0.10}
  \definecolor{otorange}{gray}{0.42}
  \definecolor{otteal}{gray}{0.68}
  \definecolor{otpurple}{gray}{0.42}
  \definecolor{otgray}{gray}{0.68}
  \def\bidSide{5.55}
  \def\panelGap{1.96}
  \def\panelDrop{0.84}
  \def\raySlope{0.84}
  \def\markedFraction{0.55}
  \def\otherFractions{0.18,0.37,0.73,0.91}
  \def\conflictText{Two winners}
  \def\leftTitle{Conflicting cutoffs}
  \def\rightTitle{A common weight}
  \def\nearFraction{0.265}
  \pgfmathsetmacro{\leftBid}{\nearFraction*\bidSide}
  \pgfmathsetmacro{\rightBid}{\bidSide-\leftBid}
  \let\bidWidth\bidSide
  \let\bidHeight\bidSide
  \let\lowerBid\leftBid
  \let\upperBid\rightBid
  \def\axisExtra{0.23}
  \tikzset{panel/.style={text=otblue, font=\small, inner sep=0pt,anchor=base}}
  \coordinate (origin) at (0,0);
  \coordinate (northWest) at (0,\bidHeight);
  \coordinate (southEast) at (\bidWidth,0);
  \coordinate (primed) at (\leftBid,\upperBid);
  \coordinate (unprimed) at (\rightBid,\lowerBid);
  \coordinate (inside) at ($(primed)!.5!(unprimed)$);
  \begin{scope}[on background layer]
    \fill[otteal!30] (northWest) rectangle (unprimed);
    \fill[otorange!34] (southEast) rectangle (primed);
    \fill[otblue!82] (primed) rectangle (unprimed);
  \end{scope}
  \draw[cutoff] (origin |- unprimed) -- (unprimed) -- (unprimed |- northWest);
  \draw[cutoff] (primed |- origin) -- (primed) -- (primed -| southEast);
  \draw[otgray,thin,densely dotted] (primed) -- (origin |- primed);
  \draw[otgray,thin,densely dotted] (unprimed) -- (unprimed |- origin);
  \draw[axis] (origin) -- (\bidWidth+\axisExtra,0) node[lbl,right] (aliceBid) {$S$};
  \draw[axis] (origin) -- (0,\bidHeight+\axisExtra) node[lbl,above] (bobBid) {$T$};
  \draw[tick] (\leftBid,0) -- ++(0,-.09) node[lbl,below] (xp) {$X'$};
  \draw[tick] (\rightBid,0) -- ++(0,-.09) node[lbl,below] (x) {$X$};
  \draw[tick] (0,\lowerBid) -- ++(-.09,0) node[lbl,left] (y) {$Y$};
  \draw[tick] (0,\upperBid) -- ++(-.09,0) node[lbl,left] (yp) {$Y'$};
  \node[corner] (primedCorner) at (primed) {};
  \node[corner] (unprimedCorner) at (unprimed) {};
  \node[winner] (bobWins) at ($(northWest)!.5!(unprimed |- primed)$)
       {\textbf{Bob wins}\\[2pt]$S<X,\ T>Y$};
  \node[winner,fill=otorange!34,inner sep=3pt] (aliceWins) at ($(southEast)!.5!(primed |- unprimed)$)
       {\textbf{Alice wins}\\[2pt]$S>X',\ T<Y'$};
  \node[lbl,below left] (leftZero) at (origin) {$0$};
  \node[text=otblue!0,font=\footnotesize\bfseries] (conflict)
       at ($(inside)+(0,.24)$) {\conflictText};
  \fill[otblue!0] ($(inside)+(-.45,-.22)$) circle[radius=1.55pt];
  \node[text=otblue!0] (bidPair) at ($(inside)+(.12,-.22)$) {$(S,T)$};
  \node[panel] (leftHeading) at (.5*\bidSide,-\panelDrop)
       {\textbf{(a)} \leftTitle};

  \begin{scope}[xshift={(\bidSide+\panelGap)*1cm}]
    \coordinate (rayOrigin) at (0,0);
    \coordinate (rayEnd) at (\bidSide,\raySlope*\bidSide);
    \coordinate (rayMarker) at ($(rayOrigin)!\markedFraction!(rayEnd)$);
    \begin{scope}[on background layer]
      \fill[otteal!30] (rayOrigin) -- (0,\bidSide) -- (\bidSide,\bidSide)
                       -- (rayEnd) -- cycle;
      \fill[otorange!34] (rayOrigin) -- (rayEnd) -- (\bidSide,0) -- cycle;
    \end{scope}
    \draw[otgray,thin,densely dotted] (rayOrigin |- rayMarker) -- (rayMarker)
                                     -- (rayMarker |- rayOrigin);
    \draw[axis] (rayOrigin) -- (\bidSide+\axisExtra,0)
          node[lbl,right] (aliceRayBid) {$S$};
    \draw[axis] (rayOrigin) -- (0,\bidSide+\axisExtra)
          node[lbl,above] (bobRayBid) {$T$};
    \node[lbl,below left] (rightZero) at (rayOrigin) {$0$};
    \draw[tick] (rayMarker |- rayOrigin) -- ++(0,-.09) node[lbl,below] (rayX) {$X$};
    \draw[tick] (rayOrigin |- rayMarker) -- ++(-.09,0) node[lbl,left] (rayY) {$Y$};
    \draw[otblue,line width=.9pt,-{Stealth[length=5pt]}]
          (rayOrigin) -- (rayEnd)
          node[pos=.72,sloped,above=3pt,lbl] (rayEquation) {$X=wY$};
    \node[corner] (pairOnRay) at (rayMarker) {};
    \foreach \fraction [count=\k] in \otherFractions
      \node[corner] (pairOnRay\k) at ($(rayOrigin)!\fraction!(rayEnd)$) {};
    \node[winner] (bobAbove) at (.28*\bidSide,.76*\bidSide)
         {\textbf{Bob wins}\\[2pt]$S<wT$};
    \node[winner] (aliceBelow) at (.773*\bidSide,.25*\bidSide)
         {\textbf{Alice wins}\\[2pt]$S>wT$};
    \node[panel] (rightHeading) at (.5*\bidSide,-\panelDrop)
         {\textbf{(b)} \rightTitle};
  \end{scope}
\end{tikzpicture}%
\caption{Bids for the full supply. Open circles mark cutoff pairs.
In (a), when \(X'<S<X\) and \(Y<T<Y'\), the pair \((X,Y)\) forces
Bob to win and \((X',Y')\) forces Alice to win. In (b), all pairs lie
on the ray \(X=wY\). The strict comparisons leave ties open.}\label{fig:cutoffs}
\end{figure}

\paragraph{Comparing cutoffs across reports.}
The same argument works whenever two mutually exclusive outcomes
can be tested on a common set of bids. Each cutoff pair must
force the first outcome strictly to its lower right and the second
strictly to its upper left. If every open rectangle between
oppositely ordered pairs contains a test, the pairs must be
ordered coordinatewise. We can thus compare price differences
even when both bidders change their reports.

\paragraph{From order to slopes.}
Fix both quantity thresholds and write \(a,b\) for the values
there. When Bob has no extra value, let \(h(b)\) be Alice's price
difference between all units and the cheapest way to meet her
threshold. Define Bob's price difference \(k(a)\) symmetrically.
The cutoffs are \(X=a+h(b)\) and \(Y=b+k(a)\).

The first step of Lemma~\ref{lem:weight} uses only this form and
the coordinatewise order. If \(a,b\) vary independently over
an open interval, \(h,k\) must be affine there with positive
reciprocal slopes. The proof uses \technique{finite differences}
and assumes no continuity. In our auction, overlapping intervals
extend the formulas to all positive values. Bounds on the price
differences eliminate the intercepts. Comparing different
thresholds gives one common slope \(w\) for \(h\), as in
Figure~\ref{fig:cutoffs}(b).
Section~\ref{sec:arbitrary} recovers the price differences for
general tables in the interval of Section~\ref{sec:prices}.

\subsection{Limits of Existing Arguments and Related Literature}\label{sec:limits}

\paragraph{Why unsold units matter.}
An \emph{affine maximizer} chooses an allocation that maximizes
a fixed weighted sum of values plus a constant specific to that
allocation. For two bidders and at least two units, Lavi, Mu'alem
and Nisan~\cite[Section~5.2, Lemma~2]{lmn03} show that any truthful
auction that beats one half and always sells all units must be
an \technique{affine maximizer} over all splits. The allocation
constants can all be set to zero.\footnote{Dobzinski and
Sundararajan~\cite[Addendum, Theorem~2.1]{ds08} obtain an affine
maximizer for two bidders under full sale and invariance to a
common rescaling of bids. They require at least three possible
allocations and impose no welfare guarantee.}

With unsold units allowed, Dobzinski and Nisan's \technique{Triage
auctions}~\cite[Section~3, Theorem~3.2]{dn11} include truthful
rules outside the affine family with welfare guarantees
arbitrarily close to one. Theorem~\ref{thm:local} restricts both
ways of assigning all unsold units to one bidder only on an
interval where both bidders must receive units.

\paragraph{Restricting the set of allocations.}
A \technique{maximal-in-range} rule maximizes welfare over a set
of allocations fixed before bidding. To beat one half it must
include every split~\cite[Section~4]{dn10}. Fix a split of all
units giving both bidders positive shares. Each bidder values
any quantity at or above her share at one dollar and any smaller
quantity at zero. Only that split yields two dollars. Giving all units to either bidder is forced
when only that bidder values the full supply and all smaller
quantities are worthless. Truthfulness alone leaves open how
the auction chooses among the splits.

\paragraph{Rescaling the bids.}
An auction is \emph{scalable} if multiplying all values by the
same positive number preserves the allocation.\footnote{Dobzinski
and Nisan~\cite[Definitions~2.4--2.5 and Proposition~2.6]{dn15}
also allow the weaker condition that prices scale by the same
factor when a bidder reporting the zero table pays nothing.}
Dobzinski and Nisan~\cite[Theorem~4.1]{dn11} characterize
\technique{scalable truthful auctions} that beat one half for
two bidders and two units. Their reduction to two units works
without scalability. They write that \textquotedblleft the hurdle
is really just in characterizing the two-item two-bidder
case\textquotedblright{}~\cite[p.~5]{dn11}. We bypass that
characterization by comparing bids for the full supply directly
across quantities.

For three or more units, their journal
version~\cite[Theorem~5.2]{dn15} states a \technique{weighted
welfare maximization} result for scalable truthful auctions
that beat one half.
Both bidders value one unit at zero, with no further restriction
on larger quantities.\footnote{The earlier version~\cite[Theorem~5.14]{dn11}
also requires each bidder to value \(m-2\) and \(m-1\) equally.}
Without scalability, Theorem~\ref{thm:zero} in Section~\ref{sec:zero}
recovers the same payments relative to the charge for reporting
zero. Either way of giving all remaining units to one bidder
maximizes weighted welfare. The original allocation does too
under the tie rule used for their algorithms. We give an example
where arbitrary ties change this conclusion. Theorem~\ref{thm:local}
applies on a disjoint domain where both bidders value one unit
at a dollar or more.

\paragraph{What approximation tells us about prices.}
For truthful combinatorial auctions, Ron, Thomas, Weinberg
and Zhang~\cite[Proposition~B.2]{rtwz24} bound the price of a
bundle relative to receiving nothing. Their two-bidder argument
uses reports that assign a fixed value to any bundle containing
a specified set and zero to all others. When these reports are
available, the bounds approach the other bidder's lost value as
the welfare guarantee approaches one.
Lemma~\ref{lem:menu} compares the price of all units with the
lowest price for at least \(i\) units, \(1\le i<m\).
On the interval of Section~\ref{sec:prices}, we determine this
price difference exactly for every guarantee above one half.

\paragraph{Exact welfare maximization.}
Nisan~\cite[Theorem~3]{nisan15} proves a \technique{lower bound of
\(\boldsymbol{2m-2}\) queries} for finding an optimal allocation.
Changing an unqueried entry can make a different split optimal.
For an approximation, the old allocation can still meet the
target, as in Table~\ref{tab:cent}. Even then, Theorem~\ref{thm:local}
can force a change because both ways of assigning the unsold
units must maximize weighted welfare.\footnote{A
recent study of Nisan's problem~\cite[accompanying working paper,
Section~3]{kor26} considers exact optimization for decreasing
marginal values and the two-query auction for general values.
Remark~3.11 there leaves the general question open.}

\paragraph{Randomization.}
Dobzinski and Dughmi~\cite[Theorem~3.20]{dd13} give a
\technique{fully polynomial-time approximation scheme} that is
\technique{truthful in expectation}. Truthful reporting maximizes
expected utility. For any \(0<\rho<1\), expected welfare is at least
\(1-\rho\) times the optimum. The running time is polynomial
in the number of bidders, \(\log m\), and \(1/\rho\). V\"ocking's \technique{universally
truthful} scheme~\cite[p.~4]{voecking19} draws a deterministic
truthful auction before bidding. Under the polynomial query budget,
each draw must fall short of any target above one half on some
input once \(2m\) exceeds the budget, by Theorem~\ref{thm:main}.
The input can depend on the draw.

\section{Model}\label{sec:model}

Alice and Bob each know their own values. The auction uses their
reports to assign units and charge each bidder a payment. We first
count the values an algorithm must read. We then allow the bidders
to exchange arbitrary messages or answer questions about demand.

\paragraph{Values and welfare.}
There are \(m\ge1\) identical indivisible units. The tables
\(A,B\) are arbitrary nondecreasing functions from \(\{0,\ldots,m\}\)
to the nonnegative reals with \(A(0)=B(0)=0\).
A feasible allocation gives Alice \(r\) units and Bob \(s\) units,
where \(r,s\) are nonnegative integers with \(r+s\le m\).
The optimal welfare is
\[
   \OPT(A,B)=\max_{r+s\le m}\{A(r)+B(s)\}.
\]
By monotonicity some optimum uses all units. The auction may
leave units unsold, so Alice's quantity gives only an upper bound
on Bob's. In the middle column of Table~\ref{tab:cent}, one unit
each yields \(204\) cents against an optimum of \(208\).

\paragraph{Incentives.}
A deterministic auction maps each pair of reports to a feasible
allocation and two real payments. Utility is quasilinear. A bidder
with true table \(F\) who gets \(\ell\) units and pays \(t\)
has utility \(F(\ell)-t\).
The auction is \emph{dominant-strategy incentive compatible} (DSIC),
or truthful, if for either bidder and every fixed report of the
other, reporting \(F\) maximizes this utility over all tables.
We allow ties both in utility and in welfare.

\paragraph{Value queries.}
A value query reads one bidder's reported value at one quantity
in \(\{1,\ldots,m\}\). A deterministic algorithm chooses its next
query or its output from the answers so far. If it uses only
value queries and skips an entry, changing just that entry to
obtain another valid table leaves the entire run unchanged.
We count only queries needed for the allocation. Computation
between queries is free.

\paragraph{Communication.}
Each bidder knows her own table. The bidders may exchange arbitrary
bit strings and use public randomness. The transcript and the
public random bits specify the allocation. We count the total
number of bits exchanged in the worst case over inputs and random
bits. Either bidder can simulate an auctioneer with no private
input. If only one bidder knows the output, sending it costs
\(O(\log m)\) additional bits.

\paragraph{Demand queries.}
A demand query offers one bidder a price for each quantity,
including zero, and a priority order for ties. Both may depend
on earlier answers. The bidder reports the first quantity in
that order maximizing value less price, together with its value.
This counts as one query regardless of the length of the price
list. An algorithm may mix value and demand queries.

\section{The Query Bound}\label{sec:bound}

Even an algorithm that only has to compute the allocation can
be forced to read every value.

\begin{theorem}[Main Theorem]\label{thm:main}
Fix an integer \(m\ge 1\) and \(1/2<\alpha\le 1\). Let a deterministic
DSIC auction for two bidders satisfy
\[
    A(r)+B(s)\ \ge\ \alpha\,\OPT(A,B)
\]
at its allocation \((r,s)\) for every pair of tables \(A,B\).
Every deterministic value query algorithm for its allocation
must query all \(2m\) distinct entries on some input.
\end{theorem}

The bound is tight. Reading both tables suffices to maximize
welfare. Since utilities are quasilinear and the feasible set is
independent of reports, \technique{Vickrey--Clarke--Groves payments} make
this rule truthful~\cite[Proposition~2.3]{dn11}. With four units,
the worst case costs eight queries whether the target is \(55\%\)
or \(100\%\).

\paragraph{Plan of the proof.}
Fix the auction in Theorem~\ref{thm:main}. Increasing Alice's value
for three units preserves the guarantee if she already gets three.
When would a decrease force a different allocation?
Section~\ref{sec:bids} compares prices across reports using the
same bids for all units. Section~\ref{sec:weight} recovers the
price differences. Section~\ref{sec:reading} uses them to force
all queries on one input. The same restriction on allocations
gives the communication bound in Section~\ref{sec:communication}
and the demand query bound in Appendix~\ref{app:demand}.

\paragraph{Prices for at least a given quantity.}
Fix \(B\). By the \technique{taxation principle}~\cite[Section~2]{dn11},
each quantity Alice can obtain has a single payment, and she
maximizes value less payment over these choices. She can always
obtain \(m\) units. If she reports zero for every smaller quantity
and more than \(B(m)/\alpha\) for \(m\), the welfare guarantee
forces this outcome.

Let \(P_i(B)\) be Alice's lowest attainable price for at least
\(i\) units, \(1\le i\le m\). The set is finite and includes
\(m\), so the minimum exists. It is nondecreasing in \(i\).

If Alice receives \(r>0\), she pays
\(P_r(B)\), since a lower payment for at least \(r\) units would
give a profitable deviation. Monotonicity of her values then gives
\begin{equation}\label{eq:menu}
    A(r)-P_r(B)\ \ge\ A(i)-P_i(B) \qquad (1\le i\le m).
\end{equation}
This holds even if \(i\) is unattainable. Write \(Q_j(A)\) for
Bob's lowest attainable price for at least \(j\) units,
\(1\le j\le m\).

\paragraph{Changing one report.}
When only one bidder changes reports from \(F\) to \(F'\), let
\(\ell,\ell'\) be her old and new quantities. By \technique{weak
monotonicity} for deterministic DSIC auctions~\cite[Lemma~1]{bclmns06},
\begin{equation}\label{eq:wm}
   (F'-F)(\ell')\ \ge\ (F'-F)(\ell).
\end{equation}
If she starts with nothing, a strict fall in value at any quantity rules it out.

\section{Comparing Bids for the Full Supply}\label{sec:bids}

Suppose \(m\ge 2\). We use Dobzinski and Nisan's
\technique{extension of a two-unit valuation}~\cite[Definition~5.1]{dn11}.
The quantity threshold is the smallest number of units with
positive value. Above it, only the full supply can have extra value.

\subsection{When does a bidder win all units?}\label{sec:switch}

Fix Alice's and Bob's thresholds \(1\le i,j<m\) with \(i+j\le m\).
Write \(a,b>0\) for the values at their thresholds and \(x,y\ge0\)
for their extra values for the full supply. Using \(\ind\) for
the indicator of a condition, we write the reports as
\[
 \begin{aligned}
 A_i(a,x)(\ell)&=a\,\ind_{\{\ell\ge i\}}+x\,\ind_{\{\ell=m\}},\\
 B_j(b,y)(\ell)&=b\,\ind_{\{\ell\ge j\}}+y\,\ind_{\{\ell=m\}}.
 \end{aligned}
\]
For example, with four units \(A_2(3,4)\) reports \((0,3,3,7)\).
We say that both thresholds are met if \(r\ge i\) and \(s\ge j\).
Suppose that
\begin{equation}\label{eq:close}
   \max\{a,b\}<2\alpha\min\{a,b\}.
\end{equation}
Since the thresholds fit, welfare \(a+b\) is feasible. If neither
bidder gets all units and one threshold is missed, welfare is
at most \(\max\{a,b\}<\alpha(a+b)\). Hence either both thresholds
are met or one bidder wins all units.

For each bidder we compare the price of all units with the
lowest price for meeting her threshold when the other bidder
has no extra value for the full supply. Suppressing \(i,j\),
we write the price differences as
\[
 \begin{aligned}
 h(b)&=P_m(B_j(b,0))-P_i(B_j(b,0)),\\
 k(a)&=Q_m(A_i(a,0))-Q_j(A_i(a,0)).
 \end{aligned}
\]
When Bob reports \(B_j(b,0)\), he cannot win all units since
that yields only \(b\). If Alice wins all units, comparison with \(i\)
in~\eqref{eq:menu} gives \(x\ge h(b)\). If she gets \(i\le r<m\),
comparison with \(m\) gives \(x\le P_m-P_r\le h(b)\).
Thus, under~\eqref{eq:close}, at \((A_i(a,x),B_j(b,0))\),
\begin{equation}\label{eq:switch}
 \begin{aligned}
    x<h(b)&\quad\Longrightarrow\quad \text{both thresholds are met},\\
    x>h(b)&\quad\Longrightarrow\quad \text{Alice wins all units}.
 \end{aligned}
\end{equation}
Interchanging bidders gives the rule for \(y\) and \(k(a)\)
when \(x=0\). We use only strict comparisons.

To bound the two price differences, take \(a=b\).
If \(x<(2\alpha-1)b\),
giving Alice all units falls short of \(2\alpha b\). If
\(x>2b/\alpha\), meeting both thresholds yields only \(2b\),
less than \(\alpha(b+x)\). Applying~\eqref{eq:switch} and its
counterpart gives, for all \(a,b>0\),
\begin{equation}\label{eq:bounds}
   (2\alpha-1)b\le h(b)\le 2b/\alpha,\qquad
   (2\alpha-1)a\le k(a)\le 2a/\alpha.
\end{equation}

\subsection{A common comparison across thresholds}\label{sec:order}

Suppose Alice and Bob bid \(S,T>0\) for all units and zero for
every smaller quantity. One of them must win all units because
the welfare guarantee is positive. We use this same pair of
bids to compare the price differences for any choice of \(i,j\).

\begin{lemma}\label{lem:order}
Fix \(m\ge2\) and an auction as in Theorem~\ref{thm:main}.
Let \(1\le i,j<m\) satisfy \(i+j\le m\), and let \(a,b>0\)
satisfy \(\max\{a,b\}<2\alpha\min\{a,b\}\). With the price
differences \(h(b),k(a)\) for these thresholds, define the
cutoffs \(X=a+h(b)\) and \(Y=b+k(a)\).
On bids \(S,T>0\) for the full supply alone, Bob wins if
\(S<X\) and \(T>Y\). Alice wins if \(S>X\) and \(T<Y\).
Any two such cutoff pairs \((X,Y)\) and \((X',Y')\), even
from different quantity thresholds, satisfy
\begin{equation}\label{eq:order}
   (X-X')(Y-Y')\ge 0.
\end{equation}
\end{lemma}

\begin{proof}
We first force Bob to win by reaching the same reports in two
ways. We then remove both bidders' values for smaller quantities
while preserving Bob's win.

\proofstep{Forcing Bob to win all units}
Suppose \(S<X\) and \(T>Y\). We choose \(u<a\), \(v>b\),
\(0\le x<h(b)\) and \(y>k(a)\) so that
\[
     S<u+x,\qquad v+y<T.
\]
Since \(h(b)>0\) by~\eqref{eq:bounds} and all comparisons at
\(X,Y\) are strict, we may take \(u,v,x,y\) close enough to
\(a,b,h(b),k(a)\) that \((u,b),(a,v),(u,v)\) all
satisfy~\eqref{eq:close}. Both changes below end at
\((A_i(u,x),B_j(v,y))\).

First fix Alice's report at \(A_i(u,x)\). Against \(B_j(b,0)\)
both thresholds are met by~\eqref{eq:switch}. When Bob changes to
\(B_j(v,y)\), his value rises strictly at his old quantity and
stays zero below \(j\). By~\eqref{eq:wm} he still gets at least \(j\).

Now fix Bob's report at \(B_j(v,y)\). Against \(A_i(a,0)\) he
wins all units since \(y>k(a)\). Alice starts with nothing.
Changing to \(A_i(u,x)\) lowers her value at every quantity
from \(i\) through \(m-1\). By~\eqref{eq:wm} she cannot get
any of them. Since \((u,v)\) satisfies~\eqref{eq:close}, the
only remaining possibility is that Bob wins all units.

\proofstep{Passing to bids for the full supply alone}
We first move Bob to his bid \(T\).
Only his value at \(m\) rises, so he keeps all units by~\eqref{eq:wm}.
We then move Alice to her bid \(S\). She still cannot win since
she starts with nothing and \(S<u+x\). Positive welfare forces
Bob to win. Interchanging bidders gives Alice's winning condition.

If \(X>X'\) and \(Y<Y'\), choose \(X'<S<X\) and \(Y<T<Y'\)
as in Figure~\ref{fig:cutoffs}(a).
These bids force two winners. Exchanging the pairs excludes the
other strict reversal.
\end{proof}

\section{A Common Weight}\label{sec:weight}

Lemma~\ref{lem:order} rules out opposite moves. We first fix the two
quantities and determine the slopes of the price differences, then
show that one weight works across quantities.

\subsection{Determining the slopes}\label{sec:slopes}

We can vary \(a\) and \(b\) independently in any interval
\((z,2\alpha z)\) with \(z>0\), since every pair in it
satisfies~\eqref{eq:close}. The argument uses \technique{finite differences}
throughout.

\begin{lemma}\label{lem:weight}
There is a single \(w>0\) such that for every \(1\le i,j<m\)
with \(i+j\le m\) and all \(a,b>0\),
\[
      h(b)=wb,\qquad k(a)=a/w .
\]
\end{lemma}

\noindent
Thus \(X=a+wb=wY\) in Lemma~\ref{lem:order}, as in
Figure~\ref{fig:cutoffs}(b).

\begin{proof}
We compare opposite corners of a rectangle. A large increase
in \(k\) on one short interval will bound the increase in \(h\)
on every interval of a given length.

\proofstep{Determining the slopes on a short interval}
Fix \(i,j\) and \(z>0\). Inside \((z,2\alpha z)\) we choose
two closed intervals of positive lengths \(D,E\), one for \(a\)
and one for \(b\). Write \(K,H\) for the respective increments
of \(k,h\) from left to right. We divide the intervals into
\(p,q\) equal pieces, respectively, for arbitrary positive
integers \(p,q\).

Take any two pieces \([a_1,a_2]\), \([b_1,b_2]\), with increments
\(\Delta k,\Delta h\). Applying~\eqref{eq:order} to the points
from \((a_2,b_1)\) and \((a_1,b_2)\) gives
\begin{equation}\label{eq:rectangle}
   (D/p-\Delta h)(\Delta k-E/q)\ge 0.
\end{equation}
If \(K/p>E/q\), some piece has \(\Delta k>E/q\). We pair this
one piece with every piece of the second interval.
By~\eqref{eq:rectangle}, each \(\Delta h\le D/p\), so
\(H\le(q/p)D\). If \(K/p<E/q\), we choose a piece with
\(\Delta k<E/q\) instead and obtain \(H\ge(q/p)D\).

If \(K\le 0\), the latter bound holds for arbitrarily large
\(q/p\), contradicting finiteness of \(H\). Hence \(K>0\).
By the \technique{density of the rationals}, we can let \(q/p\)
approach \(E/K\) from both sides. The two bounds give
\[
    \frac{H}{E}=\frac{D}{K}.
\]
Since the intervals were chosen independently, all secant slopes
of each function agree, and the two slopes are positive reciprocals.

\proofstep{Identifying one weight for all scales and thresholds}
The affine formulas agree on overlapping intervals
\((z,2\alpha z)\), which cover the positive half-line because
\(\alpha>1/2\). By \technique{connectedness}, each function is
affine on the whole half-line, with zero intercept by~\eqref{eq:bounds}.

Write \(w_{ij}\) for the slope of \(h\). As \(a=b\) ranges over
the positive reals, the points in Lemma~\ref{lem:order} trace the
entire ray \(X=w_{ij}Y\), \(Y>0\). If two slopes differed, we
could take \(Y=1\) on the ray with larger \(w_{ij}\) and \(Y'\)
just above one on the other. Then \(X>X'\) despite \(Y<Y'\), contrary
to~\eqref{eq:order}.
\end{proof}

\subsection{Price differences against an arbitrary table in the interval}\label{sec:arbitrary}

We now fix Bob's entire table. If Alice gets at least \(i\) units,
Bob can get at most \(m-i\). To make Alice win all units we have
to exclude each possible positive quantity for Bob. To prevent
her from winning all units it suffices to give Bob at least one.

\begin{lemma}\label{lem:menu}
If \(1\le B(1)\le B(m)<2\alpha\), then for every \(1\le i<m\),
\[
   P_m(B)-P_i(B)=wB(m-i).
\]
If \(1\le A(1)\le A(m)<2\alpha\), then for every \(1\le j<m\),
\(Q_m(A)-Q_j(A)=A(m-j)/w\).
\end{lemma}

\noindent
\hyperref[app:menu]{Appendix~\ref*{app:menu}} proves the lemma.
The comparisons there all end at the same table \(B\), even
though they begin with different reports by Bob.

\section{Local Welfare Maximization and Value Queries}\label{sec:reading}

The price differences constrain how the auction divides the supply
when the values in both tables lie in a short interval. We can
complete an allocation by giving all unsold units to either bidder.

\begin{theorem}[Local weighted welfare maximization]\label{thm:local}
Let \(m\ge 2\) and fix an auction as in Theorem~\ref{thm:main}.
There is a weight \(w>0\), independent of the reports, with the
following property. If every positive quantity in both tables has
value in \([1,2\alpha)\), then \(r,s>0\) and
\begin{equation}\label{eq:welfare}
   r,\ m-s\ \in\ \underset{0\le i\le m}{\arg\max}\
                 \{A(i)+wB(m-i)\}.
\end{equation}
If the maximizing split is unique, the auction implements it.
\end{theorem}

\begin{proof}
Serving both bidders yields at least two. Serving only one yields
less than \(2\alpha\), so both must receive units.
Take \(w\) from Lemma~\ref{lem:weight}. Substituting
Lemma~\ref{lem:menu} into~\eqref{eq:menu} shows that \(r\)
maximizes weighted welfare over \(1\le i\le m\). The price
difference formula extends to \(i=m\) since \(B(0)=0\).
Bob's inequality, multiplied by \(w\), shows that \(m-s\)
maximizes weighted welfare over \(0\le i<m\).
Both indices lie in \(1,\ldots,m-1\), so their splits yield
the same weighted welfare, at least as much as either endpoint.
Uniqueness gives \(r=m-s\).
\end{proof}

Thus both completions maximize weighted welfare. At a tie they
can differ. For example, in the middle column of Table~\ref{tab:cent}
with \(w=1\), the pair \(r=s=1\) satisfies~\eqref{eq:welfare}.
Its two completions each yield \(208\) cents, while the pair itself
yields \(204\). We use the restriction on each quantity separately.

We now force all entries at the interior quantities \(1,\ldots,m-1\)
on one input. With at least three units we can break a tie between
two such quantities. With two units we must compare the sole
interior quantity with winning or losing both units.

\subsection{At least three units}\label{sec:interior}

We adapt the \technique{indistinguishability argument} for exact
welfare maximization in Nisan~\cite[Theorem~3]{nisan15}. We need
a tie in weighted welfare in~\eqref{eq:welfare} and room to change
an unqueried value in either direction, even at the quantity
the auction assigns.

\begin{lemma}\label{lem:interior}
If \(m\ge 3\), there are strictly increasing tables with all
positive values in \((1,2\alpha)\) on which the auction serves
both bidders and computing its allocation requires every interior
entry of both tables.
\end{lemma}

\begin{proof}
We match Alice's increments to Bob's weighted increments. For
\(1\le i\le m\), set
\begin{equation}\label{eq:linear}
   \varepsilon=\frac{2\alpha-1}{2m(1+w)},\qquad
   A(i)=1+w\varepsilon i,\qquad B(i)=1+\varepsilon i.
\end{equation}
Both tables are strictly increasing, and every positive entry lies
in \((1,2\alpha)\). All interior quantities tie in~\eqref{eq:welfare}.

Suppose the algorithm skips \(A(i)\) for some \(1\le i<m\).
If \(i\ne r\), we raise \(A(i)\) by \(w\varepsilon/2\), making
\(i\) the unique maximizer. If \(i=r\), we lower it by the same
amount. Since \(m\ge 3\), another interior quantity now strictly
beats \(r\). Both changes preserve strict increase and the value
interval. The algorithm still returns \(r\), violating~\eqref{eq:welfare}.
For Bob we use the
same argument with \(m-s\). We change \(B(j)\) by \(\varepsilon/2\).
\end{proof}

\subsection{Two units}\label{sec:two}

When \(m=2\), the tables covered by~\eqref{eq:welfare} always
lead to a split. We go outside that interval, holding Alice's
value for the pair fixed while varying her value for one unit.

\begin{lemma}\label{lem:two}
For \(m=2\) there is an input on which each bidder gets one unit
and computing the allocation requires both one-unit values.
\end{lemma}

\noindent
The construction in \hyperref[app:two]{Appendix~\ref*{app:two}}
places Bob's extra value for the second unit between the two
price differences he faces under two auxiliary reports by Alice.

\subsection{The two remaining queries}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For \(m\ge 2\), we take the input of Lemma~\ref{lem:interior}
or Lemma~\ref{lem:two}. It forces every interior query, and neither
bidder gets all units. If the algorithm skips a bidder's value
for \(m\), we raise just that value above \(\OPT(A,B)/\alpha\),
using the original optimum. The allocation and its welfare stay
unchanged, in violation of the guarantee.

For \(m=1\), we give both bidders value one. The auction must assign
the unit. Raising the loser's value above \(1/\alpha\) or lowering
the winner's value to zero forces a different winner. Both
values must be queried.
\end{proof}

\section{Communication}\label{sec:communication}

In \technique{set disjointness}, two parties must decide whether
their bit strings have a one at the same index. We adapt the
construction of Dobzinski and Dughmi~\cite[Claim~4.7]{dd13}.
They encode a pair of bits in each split for an affine
maximizer. We keep the value of
every positive quantity in the interval of Theorem~\ref{thm:local}.
Then Alice's quantity identifies a position with the largest
bit sum, even if some units go unsold.

Fix \(m\ge3\) and an auction as in Theorem~\ref{thm:main}.
Let \(\sigma,\tau\in\{0,1\}^{m-1}\) be Alice's and Bob's strings.
Set \(\sigma_m=\tau_0=0\) so that the full-supply values stay fixed.
With \(\varepsilon\) from~\eqref{eq:linear}, put
\(\eta=\varepsilon/2\). For \(1\le i,j\le m\) take
\[
    A(i)=1+w(\varepsilon i+\eta\sigma_i),\qquad
    B(j)=1+\varepsilon j+\eta\tau_{m-j}.
\]
Since \(\eta<\varepsilon\), both tables increase strictly.
Their full-supply values are below \(2\alpha\), and for \(1\le i<m\)
\begin{equation}\label{eq:bits}
    A(i)+wB(m-i)=1+w+w\varepsilon m+w\eta(\sigma_i+\tau_i).
\end{equation}
By Theorem~\ref{thm:local}, Alice's quantity \(r\) maximizes
\(\sigma_i+\tau_i\), however the auction breaks ties.

\paragraph{Communication cost.}

Finding an exact welfare maximizer already requires linear
communication for two bidders~\cite[Section~7.2]{ns06}.
Nisan~\cite[Theorem~5]{nisan15} gives a bound of \(m-1\) bits.
Here the auction need only beat one half. The protocol need
only compute the allocation of this fixed truthful auction.\footnote{Dobzinski, Ron and
Vondr\'ak~\cite[Theorems~3.1 and~3.3]{drv22} require the protocol
itself to implement the outcome in dominant strategies. With
decreasing marginal values, they prove a communication lower
bound for exact welfare maximization under normalized payments
and give an approximation scheme.}

\begin{corollary}\label{cor:communication}
Fix \(m\ge3\) and an auction as in Theorem~\ref{thm:main}.
Every protocol that returns its allocation with probability at
least \(2/3\) on every input requires \(\Omega(m)\) bits in the
worst case. The implicit constant is independent of \(\alpha\)
and the auction. The bound holds even on strictly increasing
tables with all positive quantities valued in \([1,2\alpha)\).
For fixed \(\alpha\), the entries of these hard tables can be
encoded in \(O(\log m)\) bits each.
\end{corollary}

For fixed \(\alpha\) and \(O(\log m)\)-bit entries, one bidder
can send her table in \(O(m\log m)\) bits. The other computes
and announces the allocation in \(O(\log m)\) further bits.
On this domain the bounds differ by at most a logarithmic factor.

\begin{proof}
Each bidder forms her own table locally. If the protocol returns
an interior quantity \(r\) for Alice, the bidders exchange
\(\sigma_r\) and \(\tau_r\). They declare an intersection if both
bits are one and disjointness otherwise. They also declare
disjointness for any invalid output. By~\eqref{eq:bits}, the
test is correct whenever the allocation is correct.

We repeat the test independently a constant number of times.
A majority vote reduces the error below the constant in
Razborov's \technique{distributional lower bound} for
disjointness~\cite[p.~387]{raz92}. Under his input distribution,
some fixing of the random bits achieves this error bound.
The resulting deterministic protocol needs \(\Omega(m)\) bits
for strings of length \(m-1\). Each repetition costs only two
bits beyond the allocation protocol. Neither the number of
repetitions nor the disjointness bound depends on \(\alpha\)
or the auction.

For finite precision, let \(\delta\) be the largest power of two
strictly below \(\eta\min\{1,w\}/(1+w)\). Round each entry down
to a multiple of \(\delta\).
Each adjacent gap exceeds \(\delta\), and weighted welfare at
each split falls by less than \((1+w)\delta<w\eta\).
Thus strict increase and the interval are preserved, and no
smaller bit sum can win. By~\eqref{eq:bounds} and
Lemma~\ref{lem:weight}, \(2\alpha-1\le w\le 2/\alpha\), so
\(\delta\) is of order \(1/m\) for fixed \(\alpha\).
\end{proof}

For \(m\ge3\), the same tables force at least \(m-1\) queries even
when a deterministic algorithm may mix value and demand queries.
Appendix~\ref{app:demand} gives the proof and an upper bound
of \(m+1\) queries for exact welfare maximization.

\Needspace{17\baselineskip}
\section{When One Unit Has No Value}\label{sec:zero}

The weight in Theorem~\ref{thm:local} also governs a second
domain. Both bidders now value one unit at zero, and the values
of larger quantities can be arbitrarily far apart. This is the
domain of Dobzinski and Nisan~\cite[Definition~5.1 and
Theorem~5.2]{dn15}. They recover prices by identifying a family
of two-unit auctions that maximize weighted welfare~\cite[Lemma~5.10
and Corollary~5.14]{dn15}. We use a single two-unit auction
and need only its comparison of bids for both units.

In this section and its proof, we subtract from each bidder's
payments what she pays when she reports the zero table, holding
her opponent's report fixed. By DSIC this is the lowest attainable payment.
Write \(\bar P_i,\bar Q_j\) for the resulting minimum prices for
at least \(i,j\) units. They are nonnegative, with
\(\bar P_0(B)=\bar Q_0(A)=0\). Subtracting a constant preserves
price differences. With these prices, \eqref{eq:menu} also holds
for quantity zero on either side, even if a zero report receives
some units.

\begin{theorem}\label{thm:zero}
Fix \(m\ge 3\) and an auction as in Theorem~\ref{thm:main}.
If \(A(1)=B(1)=0\), then both completions satisfy~\eqref{eq:welfare}
with the weight of Lemma~\ref{lem:weight}. The normalized payments
at the assigned quantities are
\[
   \bar P_r(B)=w\bigl(B(m)-B(m-r)\bigr),\qquad
   \bar Q_s(A)=\bigl(A(m)-A(m-s)\bigr)/w.
\]
\end{theorem}

The starting point is a comparison of bids \(S,T>0\) for
the full supply alone. If \(S>wT\), take \(T<Y<S/w\) on the
ray of Lemma~\ref{lem:weight}. Lemma~\ref{lem:order} gives
Alice the win. Similarly, Bob wins if \(S<wT\). In
Appendix~\ref{app:zero} we apply this comparison to an auction
with two units to price a bid for at least two of the original
\(m\) units. This fixes the price of the full supply, from
which we recover the remaining payments.

\Needspace{12\baselineskip}
\paragraph{Which ties matter?}
A unique maximizing split forces the auction to implement it.
Even with ties, the allocation itself maximizes weighted welfare
if the auction chooses a feasible pair of utility-maximizing
quantities with the greatest total value. Dobzinski and
Nisan~\cite[Appendix~A.1, following Definition~A.1]{dn15} use
this convention for their algorithms.

To see why it suffices, use the minimum prices \(\bar P_i,\bar Q_j\) for
all quantities, including those never assigned exactly. Steps~1 and~2
of Appendix~\ref{app:zero} extend the payment formula to every
quantity of at least two. If giving the unsold units to Alice
increases her value, her new quantity is at least two. Both
splits in~\eqref{eq:welfare} yield the same weighted welfare, so the formula
gives her the same utility. Bob's quantity is unchanged. The
original pair would therefore violate the tie rule. The same
argument applies to Bob.

\Needspace{10\baselineskip}
\paragraph{An example with four units.}
For arbitrary ties the distinction is essential, even for a
scalable auction. On every input charge each bidder the price
in Theorem~\ref{thm:zero} for her own quantity with \(w=1\).
Choose a welfare-maximizing split with a fixed priority order,
except that for every \(\lambda>0\) we choose \((0,2)\) at
\[
     A=(0,\lambda,\lambda,\lambda),\qquad B=(0,4\lambda,4\lambda,5\lambda).
\]
The splits \((0,4)\) and \((2,2)\) both yield \(5\lambda\). Alice's
zero and Bob's two each come from an optimal split, so each
still maximizes utility at the same prices. The auction is
truthful and guarantees \(4/5\) of optimal welfare. Giving the
two unsold units to Alice strictly improves weighted welfare
for every positive weight.

\Needspace{20\baselineskip}
\section{Discussion}\label{sec:discussion}

A deterministic truthful auction gains nothing under the
polynomial query budget by treating bids differently in dollars
and cents. Even a budget of \(2m-1\) value queries for two bidders
allows no better guarantee than the two-query auction
(Theorem~\ref{thm:main}).

As the target approaches one half, the interval \([1,2\alpha)\)
shrinks. Lemma~\ref{lem:interior} still forces every interior
query for \(m\ge3\). At one half the interval disappears and
the two full-supply values suffice.

\paragraph{Open questions.}
With two units, Lemma~\ref{lem:menu} pins down Alice's price
difference \(P_2(B)-P_1(B)\) on a short interval. Outside it, how
can this difference vary with the scale of Bob's report in a
truthful auction that beats one half?

For \(m\ge3\), can such an auction compute its allocation with
at most \(m\) value and demand queries in total?
Corollary~\ref{cor:demand} leaves a gap of two queries.

\section*{AI Use Statement}
\addcontentsline{toc}{section}{AI Use Statement}

We used generative AI tools, including Codex and Claude Code, to search
the literature, develop the proofs of the lower bounds, and look for counterexamples
to intermediate claims. These tools also helped us draft the paper and write Python code.
The authors refined the prose, improved the mathematical presentation, and provided the economic interpretation of the results.

Rethlas provided a separate AI review of the arguments for
Theorems~\ref{thm:main}, \ref{thm:local} and~\ref{thm:zero},
Corollaries~\ref{cor:communication} and~\ref{cor:demand},
and the example in Section~\ref{sec:zero}.
The review was not a formal verification.

We checked all unilateral deviations in six finite auctions,
tested rounding and demand queries, and used SymPy, Z3 and cvc5
to check identities and implications. We also checked the
four-unit example symbolically. The proofs do not rely on these
computations.

\clearpage
\begingroup
\small
\newcommand{\etalchar}[1]{$^{#1}$}

\endgroup

\clearpage
\appendix
\section{Omitted Proofs}\label{app:proofs}

\subsection{Proof of Lemma~\ref{lem:menu}}\label{app:menu}

\begin{proof}
We vary Alice's extra value \(x\) while holding Bob's table \(B\)
fixed. Fix \(1\le i<m\) and let Alice report \(A_i(1,x)\).
Giving her \(i\) units and Bob one yields at least two.
Since \(B(m)<2\alpha\), Alice must get at least \(i\) units.
If Bob gets nothing, she must get all units, since otherwise
welfare would be just one.

\proofstep{Ensuring Bob receives at least one unit}
For \(0\le x<wB(m-i)\), we choose
\[
    \max\{x/w,1/(2\alpha)\}<b<B(m-i).
\]
The interval is nonempty even when \(B(m-i)=1\), since \(2\alpha>1\).
Now \((1,b)\) satisfies~\eqref{eq:close} and \(x<wb\).
Against \(B_{m-i}(b,0)\), both thresholds are met
by Lemma~\ref{lem:weight} and~\eqref{eq:switch}.
Bob gets exactly \(m-i\). Switching to \(B\) raises his value
there, so he keeps a positive quantity by~\eqref{eq:wm}.
Alice gets \(i\le r<m\), giving \(x\le P_m(B)-P_i(B)\)
by~\eqref{eq:menu} and monotonicity of the prices.

\proofstep{Excluding each positive quantity for Bob}
For \(x>wB(m-i)\), fix any \(1\le j\le m-i\). Since
\(B(j)\le B(m-i)<2\alpha\), we can choose
\[
    B(j)<b<\min\{x/w,2\alpha\}.
\]
Now \((1,b)\) satisfies~\eqref{eq:close} and \(x>wb\).
Against \(B_j(b,0)\), Alice wins all units by
Lemma~\ref{lem:weight} and~\eqref{eq:switch}. Bob starts with nothing and
his value at \(j\) falls when he reports \(B\). This excludes
\(j\) by~\eqref{eq:wm}. Every comparison ends at the same
reports \((A_i(1,x),B)\), so Bob gets nothing. Alice wins all
units, giving \(x\ge P_m(B)-P_i(B)\) by~\eqref{eq:menu}.

In both comparisons \(P_m(B)-P_i(B)\) is independent of \(x\).
Letting \(x\) approach \(wB(m-i)\) from below and above gives
equality, irrespective of the allocation at \(x=wB(m-i)\).
Interchanging bidders replaces \(w\) by \(1/w\).
\end{proof}

\subsection{Proof of Lemma~\ref{lem:two}}\label{app:two}

\begin{proof}
We need two different comparisons with Bob's extra value.
The first forces a split, and the second rules it out after
we change only Alice's value for one unit. We choose
\[
     \frac{1}{2\alpha}<c<d<e<1
\]
and set \(A=A_1(1,wd)\) and \(B=B_1(1,d/w)\).
The interval is nonempty since \(\alpha>1/2\). Both \((c,1)\)
and \((e,1)\) satisfy~\eqref{eq:close}. We keep \(B\) fixed
and compare Bob's extra value \(d/w\) with the price differences
\(k(c)=c/w\) and \(k(e)=e/w\) from Lemma~\ref{lem:weight}.

At \(A_1(e,0)\), each bidder gets one unit by~\eqref{eq:switch}
with the roles reversed, since \(d/w<k(e)\).
Switching to \(A\) raises Alice's one-unit value from \(e\) to
one. By~\eqref{eq:wm} she still gets at least one unit. The
symmetric comparison starts Bob at \(B_1(e,0)\) against \(A\),
where \(wd<h(e)\). Thus at \((A,B)\) each gets one unit.

At \(A_1(c,0)\), Bob wins both units since \(d/w>k(c)\).
Now change Alice's report to \((0,1+wd)\). She starts with
nothing and her one-unit value falls from \(c\) to zero.
By~\eqref{eq:wm} she cannot receive one unit. This last report
differs from \(A\) only at one unit.
The algorithm must query \(A(1)\) at \((A,B)\). Exchanging
bidders replaces \(w\) by \(1/w\). This forces the query to
\(B(1)\) on the same input.
\end{proof}

\clearpage
\subsection{Proof of Theorem~\ref{thm:zero}}\label{app:zero}

\begin{proof}
We apply the full-supply comparison of Section~\ref{sec:zero}
first to two units and then to \(m\).

\proofstep{Two units against the full supply}
Write \(A^S\) for a report worth \(S>0\) at \(m\) and zero
elsewhere.

In Dobzinski and Nisan's \technique{induced two-unit auction}%
~\cite[Definitions~5.3--5.4 and Proposition~5.5]{dn15}, Alice
counts zero below \(m-1\), one at \(m-1\) and two at \(m\).
Bob counts \(\min\{\ell,2\}\) at \(\ell\). Each bidder applies
her two-unit table to these counts. Return the counts
and the original payments. The counts sum to at most two and
realize every feasible pair, preserving the optimum and the
guarantee. Each deviation lifts with the same utility, so the
induced auction is truthful.

Its weight is \(w\). Against \(B_1(b,0)\), \(b>0\), Alice can
obtain exactly \(m-1\) with \(A_{m-1}(b,0)\) by~\eqref{eq:switch}
and Lemma~\ref{lem:weight}. She can also obtain \(m\) with a
large full-supply bid. Hence the induced price difference is
\(\bar P_m(B_1(b,0))-\bar P_{m-1}(B_1(b,0))=wb\), which identifies
the weight by the same lemma applied to the induced auction.
Against \(A^S\), let Bob bid \(b>0\) for at least two units.
By the induced comparison he gets at least two if \(b>S/w\)
and nothing if \(b<S/w\). Thus \(\bar Q_2(A^S)=S/w\).
The original comparison gives \(\bar Q_m(A^S)=S/w\) as well.

If \(B(1)=0\), Bob facing \(A^S\) can earn positive utility
when \(S<wB(m)\). When \(S>wB(m)\), every quantity of at least
two gives him negative utility. Positive welfare then forces
Alice to win all units. Varying \(S>0\) on the two sides gives
\(\bar P_m(B)=wB(m)\), including \(B(m)=0\) by nonnegativity.
Symmetrically \(\bar Q_m(A)=A(m)/w\) whenever \(A(1)=0\).

\proofstep{Prices for at least two units}
Fix \(B(1)=0\), \(2\le i<m\) and \(j=m-i\).
For any \(a>\bar P_i(B)\), the report \(A_i(a,0)\) earns positive
utility, so Alice receives at least \(i\). Bob can buy all units
for \(a/w\) and receives at most \(j\). Thus
\(B(j)\ge B(m)-a/w\). Letting \(a\) decrease to \(\bar P_i(B)\)
gives \(\bar P_i(B)\ge w(B(m)-B(j))\).
If \(B(j)=0\), monotonicity and Step~1 give equality.
Otherwise \(j\ge2\).

For the reverse bound, choose \(a>\max\{wB(m),B(j)\}\)
and \(0\le x<wB(j)\). Put \(A=A_i(a,x)\).
We show that Bob can obtain at least \(j\) units for at most
\(x/w\). For any \(0\le y<a/w\), consider \((A,B_j(a,y))\).
Both thresholds are met. Indeed, take \(b<a\) close enough to
\(a\) that~\eqref{eq:close} holds, \(x<wb\) and \(y<b/w\).
Against \(A\), Bob gets \(j\) at \(B_j(b,0)\)
by~\eqref{eq:switch} and Lemma~\ref{lem:weight}.
Since his value at \(j\) rises at \(B_j(a,y)\), he keeps at
least \(j\) by~\eqref{eq:wm}. Against \(B_j(a,y)\), Alice likewise
gets \(i\) at \(A_i(b,0)\) and keeps at least \(i\) on moving to \(A\).
Since \(i+j=m\), Bob gets exactly \(j\). Comparing with \(m\)
and letting \(y\) increase to \(a/w\) gives
\[
     \bar Q_j(A)\le \bar Q_m(A)-a/w=x/w.
\]
Return to \((A,B)\). Bob earns positive utility since \(x/w<B(j)\).
Alice earns positive utility since \(a>\bar P_m(B)\).
Thus \(i\le r<m\) and \(x\le \bar P_m(B)-\bar P_i(B)\)
by~\eqref{eq:menu}. Letting \(x\) increase to \(wB(j)\)
gives equality in the lower bound.

\proofstep{One unit and the two completions}
Suppose Alice gets one unit with \(A(1)=0\). She must pay zero.
If \(B(m)>B(m-1)\), choose
\(0<a<\alpha(B(m)-B(m-1))\).
Against \(A_1(a,0)\), a full-supply bid above \(a/\alpha\)
forces Bob to win all units by the welfare guarantee. Hence
\(\bar Q_m(A_1(a,0))\le a/\alpha\). At his actual table \(B\)
Bob would strictly prefer all units to any smaller quantity.
Yet Alice would earn positive utility since \(\bar P_1(B)=0\),
contradicting feasibility.
Thus \(B(m)=B(m-1)\), proving the formula at one.
Symmetry gives Bob's payment.

Alice's utility is \(A(r)+wB(m-r)-wB(m)\). By~\eqref{eq:menu}
and Steps~1--2, no split except possibly \(i=1\) yields higher
weighted welfare. But \(i=0\) does at least as well as \(i=1\)
since \(A(1)=0\). Bob's comparison gives the result for \(m-s\).
\end{proof}

\clearpage
\section{Demand Queries}\label{app:demand}

Fix \(m\ge3\). We use the demand queries of Section~\ref{sec:model}
and the tables of Section~\ref{sec:communication}. For
\(1\le i<m\), Alice's value at \(i\) and Bob's at \(m-i\)
encode the pair \((\sigma_i,\tau_i)\). By~\eqref{eq:bits} and
Theorem~\ref{thm:local}, Alice's quantity must maximize the bit sum.

We adapt the \technique{demand query adversary} of Nisan and
Segal~\cite[Sections~4--5, Proposition~2]{ns05}. They pair
complementary bundles of distinct items. Here the pairs are
complementary quantities. We can fix the value of the quantity
demanded without fixing the values of its competitors.

\begin{appendixcorollary}\label{cor:demand}
Fix \(m\ge3\) and an auction as in Theorem~\ref{thm:main}.
Every deterministic algorithm that computes its allocation
using value and demand queries needs at least \(m-1\) queries
on some input. Each demand query specifies the priority order
for ties and returns both a quantity and its value.
\end{appendixcorollary}

\begin{proof}
We keep pairs of bits free, meaning that either bit can still
be set to zero or one independently. We fix at most one new pair
per query. One free pair suffices to rule out the algorithm's
proposed allocation.

Initially all \(m-1\) pairs \((\sigma_i,\tau_i)\) are free.
When a bidder is queried, we temporarily set all her free bits
to one and give the resulting answer. If the queried or demanded
quantity uses a free bit, we fix that bit to one and its partner
to zero. Every assignment of the remaining bits preserves the
answer. In a demand query the chosen value stays fixed and
competing values can only fall, so the priority order still
selects the same quantity.

Each answer names or evaluates a single quantity, whose value
depends on at most one bit. Thus after fewer than \(m-1\) queries
at least one pair is free. Theorem~\ref{thm:local} requires
Alice's output \(r\) to be interior. If a free index differs
from \(r\), set its pair to \((1,1)\) and every other free pair
to \((1,0)\). If only \(r\) is free, set its pair to \((0,0)\).
Another index exists since \(m\ge3\), and its bit sum is one.
In either case the answers are unchanged and \(r\) fails to
maximize the bit sum, contradicting~\eqref{eq:bits} and
Theorem~\ref{thm:local}.
\end{proof}

For comparison, \(m+1\) queries suffice to compute an allocation
maximizing welfare. Read Bob's table and offer Alice prices given
by Bob's \technique{dual valuation}~\cite[Section~6, equation~(4)]{ns06},
\(B(m)-B(m-i)\) for \(0\le i\le m\). Give her the quantity she
demands and Bob the rest. These prices make Alice maximize
welfare. The count covers the allocation alone.


\begin{thebibliography}{RTWZ24}

\bibitem[BCL{\etalchar{+}}06]{bclmns06}
Sushil Bikhchandani, Shurojit Chatterji, Ron Lavi, Ahuva Mu'alem, Noam Nisan,
  and Arunava Sen.
\newblock Weak monotonicity characterizes deterministic dominant-strategy
  implementation.
\newblock {\em Econometrica}, 74(4):1109--1132, 2006.
\newblock Lemma~1 on p.~6 of the 30-page manuscript.

\bibitem[DD13]{dd13}
Shahar Dobzinski and Shaddin Dughmi.
\newblock On the power of randomization in algorithmic mechanism design.
\newblock {\em SIAM Journal on Computing}, 42(6):2287--2304, 2013.
\newblock Numbering follows arXiv:0904.4193v2.

\bibitem[DN07]{dn07}
Shahar Dobzinski and Noam Nisan.
\newblock Mechanisms for multi-unit auctions.
\newblock In {\em Proceedings of the 8th ACM Conference on Electronic
  Commerce}, pages 346--351, 2007.

\bibitem[DN10]{dn10}
Shahar Dobzinski and Noam Nisan.
\newblock Mechanisms for multi-unit auctions.
\newblock {\em Journal of Artificial Intelligence Research}, 37:85--98, 2010.

\bibitem[DN11]{dn11}
Shahar Dobzinski and Noam Nisan.
\newblock Multi-unit auctions: Beyond {Roberts}.
\newblock In {\em Proceedings of the 12th ACM Conference on Electronic
  Commerce}, pages 233--242, 2011.
\newblock Numbering follows arXiv:1004.1449v2.

\bibitem[DN15]{dn15}
Shahar Dobzinski and Noam Nisan.
\newblock Multi-unit auctions: Beyond {Roberts}.
\newblock {\em Journal of Economic Theory}, 156:14--44, 2015.
\newblock Numbering follows the authors' April 2014 manuscript.

\bibitem[DRV22]{drv22}
Shahar Dobzinski, Shiri Ron, and Jan Vondr{\'a}k.
\newblock On the hardness of dominant strategy mechanism design.
\newblock In {\em Proceedings of the 54th Annual ACM SIGACT Symposium on Theory
  of Computing}, pages 690--703, 2022.
\newblock Full version, arXiv:2206.00334.

\bibitem[DS08]{ds08}
Shahar Dobzinski and Mukund Sundararajan.
\newblock On characterizations of truthful mechanisms for combinatorial
  auctions and scheduling.
\newblock In {\em Proceedings of the 9th ACM Conference on Electronic
  Commerce}, pages 38--47, 2008.
\newblock See the separate five-page addendum, Theorem~2.1, p.~2.

\bibitem[Kor26]{kor26}
Moran Koren.
\newblock An {AI} co-mathematician vs.\ 24 open {EconCS} problems, 2026.
\newblock July 6. Accompanying working paper \texttt{multi-unit-dsic}, in
  \texttt{morankor/econcs-comath-results}.

\bibitem[LMN03]{lmn03}
Ron Lavi, Ahuva Mu'alem, and Noam Nisan.
\newblock Towards a characterization of truthful combinatorial auctions.
\newblock In {\em Proceedings of the 44th Annual IEEE Symposium on Foundations
  of Computer Science}, pages 574--583, 2003.

\bibitem[Nis15]{nisan15}
Noam Nisan.
\newblock Algorithmic mechanism design: Through the lens of multiunit auctions.
\newblock In H.~Peyton Young and Shmuel Zamir, editors, {\em Handbook of Game
  Theory with Economic Applications}, volume~4, pages 477--515. Elsevier, 2015.
\newblock Numbering follows the January 21, 2014 manuscript.

\bibitem[Nis26]{nisan26}
Noam Nisan.
\newblock Dominant-strategy incentive-compatible mechanisms for multiunit
  auctions.
\newblock EconCS-Bench, 2026.
\newblock
  \href{https://github.com/aieconcs/econcs-bench/blob/main/multi-unit-dsic/PROBLEM.md}{Problem
  statement}.

\bibitem[NS05]{ns05}
Noam Nisan and Ilya Segal.
\newblock Exponential communication inefficiency of demand queries.
\newblock In {\em Proceedings of the 10th Conference on Theoretical Aspects of
  Rationality and Knowledge}, pages 158--164, 2005.

\bibitem[NS06]{ns06}
Noam Nisan and Ilya Segal.
\newblock The communication requirements of efficient allocations and
  supporting prices.
\newblock {\em Journal of Economic Theory}, 129(1):192--224, 2006.

\bibitem[Raz92]{raz92}
Alexander~A. Razborov.
\newblock On the distributional complexity of disjointness.
\newblock {\em Theoretical Computer Science}, 106(2):385--390, 1992.

\bibitem[RTWZ24]{rtwz24}
Shiri Ron, Clayton Thomas, S.~Matthew Weinberg, and Qianfan Zhang.
\newblock Communication separations for truthful auctions: Breaking the
  two-player barrier.
\newblock In {\em Proceedings of the 65th IEEE Annual Symposium on Foundations
  of Computer Science}, pages 386--405, 2024.
\newblock Full version, arXiv:2409.08241.

\bibitem[V{\"o}c19]{voecking19}
Berthold V{\"o}cking.
\newblock A universally-truthful approximation scheme for multi-unit auctions.
\newblock {\em Games and Economic Behavior}, 113:4--16, 2019.

\end{thebibliography}
\end{document}